\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{fvextra}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareUnicodeCharacter{00A7}{\S}
\DeclareUnicodeCharacter{00D7}{$\times$}
\DeclareUnicodeCharacter{2192}{$\to$}
\DeclareUnicodeCharacter{2200}{$\forall$}
\DeclareUnicodeCharacter{00AC}{$\neg$}
\DeclareUnicodeCharacter{27E8}{$\langle$}
\DeclareUnicodeCharacter{27E9}{$\rangle$}
\newcommand{\BGShuffleAxioms}{\texttt{[propext]}}
\newcommand{\REPOSTATUS}{Both files are in commit \texttt{8a7e6fb} of the repository.}

\begin{document}

\title{A counterexample to Butler and Graham's Conjecture 1 on
shuffling weight functions}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{16 December 2026}

\maketitle

\begin{abstract}
Butler and Graham \cite{bg} define a shuffling weight function on the
subscripts $0,\ldots,N-1$ and give in Section~2.1 an algorithm that
produces one; Conjecture~1 (arXiv p.~6; journal p.~128) asserts that the
weight function produced by the algorithm is symmetric, i.e.\ that
$\phi(i)+\phi(N-1-i)$ is independent of $i$. For $(k,n)=(6,32)$,
$N=kn=192$, the algorithm produces the weight function
$\phi=\phi(6,32)$ with $\phi(0)+\phi(191)=0+14=14$, whereas
$\phi(38)+\phi(153)=3+10=13$. The four indices
$\{38,76,115,153\}$ violate symmetry. We verify that $\phi$ satisfies
Definition~1 of \cite{bg}, so it is a valid output of the algorithm
and not a counterexample of the ``illegal output'' kind. The
computation is formalized in Lean~4 with no imports and checked by
the Lean kernel; the statement is
\texttt{BGShuffle.not\_symmetric\_6\_32}.
\end{abstract}

\section{Introduction}

We follow \cite{bg}. A deck of $N$ cards with ordered labels is split
into $k$ stacks of $n$ cards each; the top cards of the $k$ stacks
are sorted by label and placed on the shuffled stack, and this is
repeated. In terms of subscripts $0,\ldots,N-1$, if $N=k^tq=kn$
with $t\ge1$ maximal and $n=k^{t-1}q$, the subscripts in column
$\ell\in\{0,\ldots,n-1\}$,
\[
\ell,\ \ell+n,\ \ldots,\ \ell+(k-1)n,
\]
are sorted and sent to the block $k\ell,k\ell+1,\ldots,k\ell+(k-1)$
(arXiv version \cite{bg}, Section~2, p.~3; journal version,
Section~2, pp.~124--125). A weight function on the subscripts
encodes this shuffling as a poset. Definition~1 of \cite{bg}
(arXiv p.~3; journal p.~124) calls a map
$\phi:\{0,\ldots,N-1\}\to\mathbb{Z}$ a \emph{shuffling weight
function} if for every $\ell\in\{0,1,\ldots,n-1\}$:
\[
\{\phi(\ell),\phi(\ell+n),\ldots,\phi(\ell+(k-1)n)\}
 = \{\phi(k\ell),\phi(k\ell+1),\ldots,\phi(k\ell+(k-1))\}
\tag{i}
\]
and
\[
\phi(k\ell)<\phi(k\ell+1)<\cdots<\phi(k\ell+(k-1)). \tag{ii}
\]
The first condition is equality of multisets; the second says the
weights are strictly increasing in each block.

Section~2.1 of \cite{bg} (arXiv p.~5; journal pp.~126--127) gives an
algorithm that produces a shuffling weight function (Theorem~1 of
\cite{bg}, arXiv p.~5; journal p.~127). Conjecture~1 of \cite{bg}
(arXiv p.~6; journal p.~128) reads, verbatim:
\begin{quote}
Conjecture 1. The shuffling weight function produced by the algorithm
is symmetric.
\end{quote}
Here a weight function is called symmetric when $\phi(i)+\phi(N-1-i)$
is independent of $i$ (this is how the symmetry is introduced there,
on the example $N=32$, $k=4$: $\phi(i)+\phi(31-i)$ is independent of
$i$; arXiv p.~6, journal p.~128). The parameter pair
$(k,n)=(6,32)$ is a legitimate pair in the paper's convention:
$N=192=6\cdot32$, $t=1$ and $q=32$, since $6^2=36$ does not divide
$192$.

\begin{theorem}\label{thm-main}
Let $\phi$ be the weight function produced by the algorithm of
Section~2.1 of \cite{bg} for $(k,n)=(6,32)$, $N=192$. Then
$\phi(0)+\phi(191)=14$ and $\phi(38)+\phi(153)=13$; in particular
$\phi(i)+\phi(191-i)$ is not independent of $i$, and Conjecture~1 of
\cite{bg} fails for $(k,n)=(6,32)$.
\end{theorem}

The weight function $\phi$ is given in full in Section~\ref{sec:counter},
where it is also checked that $\phi$ satisfies Definition~1.
Section~\ref{sec:obs3} explains why Observation~3 of \cite{bg} (the
symmetry of the shuffling map) does not force symmetry of the
weights. Section~\ref{sec:more} records a second asymmetric pair
$(6,64)$, a scan of all $k,n$ with $kn\le400$, and the alternative
reading of the algorithm with highest uncrossed cells. Section~\ref{sec:lean}
describes the Lean~4 formalization; Section~\ref{sec:comp} records
computational checks, which are not part of the proof.

\section{The algorithm of Section 2.1}\label{sec:alg}

We state the algorithm of Section~2.1 of \cite{bg} (arXiv p.~5;
journal pp.~126--127) with the paper's notation, adding the
correspondences to the Lean definitions of Section~\ref{sec:lean}.

\begin{enumerate}
\item[(1)] Set $\mathit{weight}=0$ and construct the $k\times n$ array
whose entry in row $i$ and column $j$ ($0\le i\le k-1$,
$0\le j\le n-1$) is
\[
a:b=(i+kj):\bigl((i+kj)\bmod n\bigr).
\]
In Lean, \texttt{rem} is the list of columns, each a list of the rows
not yet crossed out; cell $(i,j)$ generates the pair $(j,\ b)$ via
the expression \texttt{(i + k * j) \% n} of \texttt{edgesOf}.
\item[(2)] While there are still cells which have not been crossed
out, do the following.
\begin{enumerate}
\item[(i)] Construct a directed graph on the vertices
$\{0,1,\ldots,n-1\}$ by letting $j\to b$ where $j$ is the column and
$b$ is the second component of the entry $a:b$ in the \emph{lowest} cell of column $j$ which
has not been crossed out (if all cells of column $j$ have been
crossed out, $j$ is an isolated node). ``Lowest'' means the
smallest row $i$ still present, i.e.\ the head of the remaining-row
list of column $j$; in Lean this is the pattern \texttt{some (i ::
\_) => some (j, (i + k * j) \% n)} in \texttt{edgesOf}.
\item[(ii)] Find \emph{all} directed cycles in the graph. For each
edge of each directed cycle let $\phi(a)=\mathit{weight}$, where $a$
comes from the cell that generated the edge. The directed graph has
outdegree $1$ at every non-isolated vertex, so its cycle nodes are
found by leaf pruning: \texttt{pruneStep} removes every vertex that
no surviving vertex points to, \texttt{prune} iterates this with fuel
$n$, and \texttt{cycleNodes} returns the surviving vertices. All
cycles of one round receive the \emph{same} current weight.
\item[(iii)] Cross out all cells which were used to assign a weight.
In Lean, \texttt{crossOff} drops the head row of column $j$.
\item[(iv)] Increase $\mathit{weight}$ by $1$.
\end{enumerate}
\end{enumerate}

The main loop is \texttt{algAux}, with fuel $N=kn$ (at least one cell
is crossed out per round); \texttt{phi k n} runs \texttt{algAux} from
the initial remaining-row lists
\texttt{(List.range n).map fun j => (List.range k).map fun i => i},
the sentinel weight list \texttt{List.replicate (k * n) 999} and
$\mathit{weight}=0$. For $(6,32)$ the loop performs $15$ rounds
(weights $0$ to $14$) and assigns all $192$ cells. Each column
contributes at most one cell per round, and its cells are crossed out
from the lowest uncrossed one upward, so the weights assigned in
column $j$ of the array increase strictly with the row $i$ (with
possible gaps); since the entries $i+kj$ ($0\le i\le k-1$) of column
$j$ form the $j$-th block, this gives condition~(ii) in the proof of
Theorem~1 of \cite{bg}. The Lean
definition \texttt{symmetric k n} is
\[
\forall i\in\{0,\ldots,N-1\}:\quad
\phi(i)+\phi(N-1-i)=\phi(0)+\phi(N-1),
\]
which is the paper's ``$\phi(i)+\phi(N-1-i)$ is independent of $i$''.

\section{\texorpdfstring{The counterexample $(k,n)=(6,32)$}{The counterexample (k,n)=(6,32)}}\label{sec:counter}

For $(k,n)=(6,32)$ the algorithm of Section~\ref{sec:alg} produces
the weight function $\phi$ whose value at the cell $(i,j)$,
i.e.\ at the subscript $a=i+6j$, is given in
Tables~\ref{tab:left} and~\ref{tab:right}. The two tables are the two
halves $j=0,\ldots,15$ and $j=16,\ldots,31$ of the $6\times32$ array.
Underlined entries are the base pair $a=0$ and $a=191$ of the
symmetry test; bold entries are the four violating indices
$a\in\{38,76,115,153\}$.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{c|cccccccccccccccc}
$i\backslash j$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 \\ \hline
$i=0$ & \underline{0} & 1 & 3 & 4 & 1 & 2 & 1 & 2 & 2 & 3 & 2 & 3 & 3 & 4 & 3 & 4 \\
$i=1$ & 1 & 2 & 4 & 5 & 2 & 3 & 2 & 3 & 3 & 4 & 3 & 4 & 4 & 5 & 4 & 5 \\
$i=2$ & 7 & 8 & 6 & 7 & 6 & 7 & \textbf{3} & 5 & 7 & 8 & 5 & 6 & 5 & 6 & 6 & 7 \\
$i=3$ & 8 & 9 & 7 & 8 & 7 & 8 & 5 & 6 & 8 & 9 & 6 & 7 & 6 & 7 & 7 & 8 \\
$i=4$ & 10 & 11 & 10 & 11 & 9 & 10 & 11 & 12 & 10 & 11 & 10 & 11 & \textbf{7} & 9 & 11 & 12 \\
$i=5$ & 11 & 12 & 11 & 12 & 10 & 11 & 12 & 13 & 11 & 12 & 11 & 12 & 9 & 10 & 12 & 13
\end{tabular}
\caption{Values $\phi(a)$ of the weight function $\phi=\phi(6,32)$
at $a=i+6j$, columns $j=0,\ldots,15$.}\label{tab:left}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{c|cccccccccccccccc}
$i\backslash j$ & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30 & 31 \\ \hline
$i=0$ & 1 & 2 & 4 & 5 & 2 & 3 & 2 & 3 & 1 & 2 & 3 & 4 & 2 & 3 & 2 & 3 \\
$i=1$ & 2 & 3 & 5 & \textbf{6} & 3 & 4 & 3 & 4 & 2 & 3 & 4 & 5 & 3 & 4 & 3 & 4 \\
$i=2$ & 6 & 7 & 7 & 8 & 7 & 8 & 5 & 6 & 8 & 9 & 6 & 7 & 6 & 7 & 5 & 6 \\
$i=3$ & 7 & 8 & 8 & 9 & 8 & 9 & 6 & 7 & 9 & \textbf{10} & 7 & 8 & 7 & 8 & 6 & 7 \\
$i=4$ & 9 & 10 & 9 & 10 & 10 & 11 & 10 & 11 & 11 & 12 & 11 & 12 & 9 & 10 & 12 & 13 \\
$i=5$ & 10 & 11 & 10 & 11 & 11 & 12 & 11 & 12 & 12 & 13 & 12 & 13 & 10 & 11 & 13 & \underline{14}
\end{tabular}
\caption{Values $\phi(a)$ of $\phi(6,32)$ at $a=i+6j$ for columns
$j=16,\ldots,31$.}\label{tab:right}
\end{table}

The table is indexed by the cell $(i,j)$ of the array of
Section~\ref{sec:alg}: subscript $a=i+6j$ sits in row $i$ and column
$j$. The four violating indices and the base pair are located at
\[
\begin{array}{lll}
a=0:\ (i,j)=(0,0), & a=191:\ (i,j)=(5,31), & a=38:\ (i,j)=(2,6),\\
a=76:\ (i,j)=(4,12), & a=115:\ (i,j)=(1,19), & a=153:\ (i,j)=(3,25).
\end{array}
\]
Their values are
\[
\phi(0)=0,\quad \phi(191)=14,\quad
\phi(0)+\phi(191)=14,
\]
\[
\phi(38)=3,\quad \phi(153)=10,\quad
\phi(38)+\phi(153)=13,
\]
\[
\phi(76)=7,\quad \phi(115)=6,\quad
\phi(76)+\phi(115)=13.
\]
The reflection $i\mapsto191-i$ pairs $38$ with $153$ and $76$ with
$115$. Across all $192$ indices the sum $\phi(i)+\phi(191-i)$ takes
only the values $14$ (at $188$ indices) and $13$ (at the four indices
$38,76,115,153$). Thus $\phi$ is not symmetric and
Theorem~\ref{thm-main} holds.

\paragraph{$\phi$ satisfies Definition 1.}
We check the two conditions of Definition~1 of \cite{bg} directly on
the table. For every $\ell\in\{0,\ldots,31\}$ the multiset of column
values $\{\phi(\ell+32i):0\le i\le5\}$ equals the multiset
$\{\phi(6\ell+t):0\le t\le5\}$ of the block at $\ell$; all $32$
columns pass. For example, at $\ell=0$ both multisets are
$\{0,1,7,8,10,11\}$, at $\ell=6$ both are $\{1,2,3,5,11,12\}$, at
$\ell=25$ both are $\{2,3,9,10,12,13\}$, and at $\ell=31$ both are
$\{3,4,6,7,13,14\}$. Moreover, for every $\ell$ the block values
satisfy
\[
\phi(6\ell)<\phi(6\ell+1)<\cdots<\phi(6\ell+5);
\]
all $32$ blocks are strictly increasing. Hence $\phi$ is a shuffling
weight function in the sense of Definition~1. This is also what
Theorem~1 of \cite{bg} predicts for any output of the algorithm; the
point of checking it explicitly is to rule out the possibility that
the asymmetric value arises from an invalid or incomplete output.
The range of $\phi$ is $\{0,\ldots,14\}$: weights $0$ and $14$ occur
once each (at $a=0$ and $a=191$), and every cell is assigned.

\paragraph{A short description of the anomaly.}
In Tables~\ref{tab:left} and~\ref{tab:right}, each column $j$
consists of the subscripts $i+6j$ ($0\le i\le5$), which is literally
the $j$-th block of Definition~1; hence the strict increase down
each table column is Definition~1(ii) directly (by contrast, along a
Definition~1 column $\ell,\ell+32,\ldots,\ell+5\cdot32$ the weights
need not increase with the index, e.g.\ $\phi(64)=10>\phi(96)=1$).
What fails is the
correspondence between the weights of reflected cells. The cell
$a=38$ sits at $(i,j)=(2,6)$ with weight $3$, while the reflected
cell $191-38=153$ sits at $(i,j)=(3,25)$ with weight $10$; the sum
$3+10=13$ is one less than the base sum $0+14=14$ of the reflected
corner pair $(0,0)$ and $(5,31)$. Likewise the reflected pair
$76=(4,12)$ and $115=(1,19)$ has weights $7$ and $6$, summing to
$13$. The strict increase fixes only the order of weights within
each column and block, not the offsets between a cell and its
reflected partner.

\section{Observation 3 and the symmetry of the weights}\label{sec:obs3}

The paper observes that the shuffling poset is symmetric under
$i\mapsto N-1-i$: Observation~3 of \cite{bg} (arXiv p.~6; journal
p.~128) states, verbatim,
\begin{quote}
Observation 3. In the shuffling poset $i\to j$ if and only if
$N-1-i\to N-1-j$.
\end{quote}
Given a weight function $\phi$, the paper maps each column to the
block of the same multiset of weights in increasing order of weight
(arXiv p.~4; journal p.~125): this defines a bijection $f$ on
$\{0,\ldots,N-1\}$ with $\phi(f(a))=\phi(a)$, whose cycles are the
elements of the shuffling poset, each cycle having height equal to
the common value of $\phi$ on it. For $\phi=\phi(6,32)$ we computed $f$ and found that
\[
f(191-i)=191-f(i)\quad\text{for all } 0\le i\le191;
\]
that is, Observation~3 holds for this weight function without
exception. The weights are preserved by $f$, whereas the reflection
$i\mapsto191-i$ carries cycles to cycles without enforcing a constant
sum $\phi(i)+\phi(191-i)$ across mirrored pairs.

Concretely, in the poset of $\phi(6,32)$ the indices $38$ and $153$
are each cycles of $f$ of length $1$: $f(38)=38$ and $f(153)=153$,
so they are fixed points of the shuffling map, and their heights are
\[
\phi(38)=3,\qquad \phi(153)=10.
\]
The reflection $i\mapsto191-i$ swaps these two fixed points, since
$191-38=153$; similarly it swaps the fixed points $0$ and $191$
(with heights $0$ and $14$), and the fixed points $76$ and $115$
(with heights $7$ and $6$). Observation~3 constrains the
\emph{mapping} $f$ and its cycles as a graph: it says that the
reflection carries the directed graph of $f$ to itself, and hence
carries a cycle of $f$ to a cycle of $f$. It does not say anything
about the heights of two mirrored cycles. The height of a cycle is
defined through the weight function $\phi$, and $\phi$ is only
determined on each cycle separately; the reflection identifies the
cycle $\{38\}$ with the cycle $\{153\}$ without forcing their
weights to be equal or to sum to a fixed constant. The base sum
$\phi(0)+\phi(191)=14$ is a particular pair of mirrored cycles whose
heights happen to add to $14$; nothing in Observation~3 propagates
the value of that sum to the other mirrored pairs. In the data,
$\phi(191-a)=14-\phi(a)$ holds at $188$ of the $192$ indices and
fails exactly at the four indices $a\in\{38,76,115,153\}$. This is
where the passage in \cite{bg} from the map symmetry of
Observation~3 to Conjecture~1 breaks: symmetry of the map does not
imply symmetry of the weights.

The paper also notes (arXiv p.~6; journal p.~128) that a symmetric
weight function always exists: if $\phi_{\mathrm{up}}$ is the output
of the algorithm and $\phi_{\mathrm{down}}$ is the output of the
modified algorithm (highest cells, working down), then
$\phi_{\mathrm{up}}+\phi_{\mathrm{down}}$ is a shuffling weight
function and is symmetric. This construction is consistent with the
counterexample: it produces a different weight function, not the
output $\phi_{\mathrm{up}}$ of the algorithm of Section~2.1. For
$(6,32)$ the sum $\phi_{\mathrm{up}}+\phi_{\mathrm{down}}$ is
indeed symmetric in our computation (Section~\ref{sec:more}), while
$\phi_{\mathrm{up}}$ is not.

\section{Further cases and alternative reading}\label{sec:more}

All numbers in this section and in Section~\ref{sec:comp} are
computational observations recorded in the logs named there; they are
not part of the proof of Theorem~\ref{thm-main}.

\paragraph{The pair $(6,64)$.}
The algorithm for $(k,n)=(6,64)$, $N=384$, performs $18$ rounds
(weights $0$ to $17$), satisfies Definition~1, and is asymmetric:
\[
\phi(0)=0,\quad \phi(383)=17,\quad \phi(0)+\phi(383)=17,
\]
while
\[
\phi(76)=9,\quad \phi(307)=7,\quad
\phi(153)=12,\quad \phi(230)=4,\quad
\phi(76)+\phi(307)=\phi(153)+\phi(230)=16.
\]
The bad index set is $\{76,153,230,307\}$, four indices out of $384$.

\paragraph{The scan of $kn\le400$.}
Running the algorithm of Section~2.1 for all pairs
$(k,n)$ with $k\ge2$, $n\ge1$ and $kn\le400$ (there are $2068$ such
pairs) and testing symmetry yields exactly two asymmetric pairs:
\[
(k,n)=(6,32),\ N=192,\qquad (k,n)=(6,64),\ N=384.
\]
Both have $k=6$. For $k=1$ all $400$ values $1\le n\le400$ are
symmetric. This scan is a finite computational check, not a proof
that no other counterexamples exist; in particular it says nothing
about $kn>400$. The three anchor tables printed in \cite{bg}
--- $N=12$, $k=3$ (arXiv p.~3; journal p.~125), $N=24$, $k=6$
(arXiv p.~12; journal p.~137) and $N=32$, $k=4$ (Appendix, arXiv
p.~14; journal p.~138) --- are reproduced exactly by the same code.

\paragraph{The alternative reading: highest uncrossed cells.}
At the end of Section~2.1 the paper notes that one could instead use
the highest cell which has not been crossed out and then decrease the
weight by $1$ (arXiv p.~5; journal p.~127). We computed the variants
for $(6,32)$:
\begin{itemize}
\item highest cell, weight increasing $0,1,2,\ldots$: call the result
$h$. Then $h(i)=\phi(191-i)$ exactly, its base sum is
$h(0)+h(191)=14+0=14$, and $h(38)+h(153)=10+3=13$; the bad set is
again $\{38,76,115,153\}$. This $h$ does not satisfy
Definition~1(ii) (the block at $\ell=0$ is not increasing), as
expected for this choice of weight direction.
\item highest cell, weight decreasing $0,-1,-2,\ldots$: the result is
$-h$. Its base sum is $-14$, the mirrored pair at $38,153$ sums to
$-10-3=-13$, the bad set is the same, and it satisfies Definition~1.
\item the nonnegative reflected form $\max(h)-h$ (here $14-h$): base
sum $14$; the pair $38,153$ gives values $4$ and $11$, summing to
$15$; the bad set is again $\{38,76,115,153\}$ and Definition~1
holds.
\end{itemize}
The bad index set is the same in all three forms because each is an
affine function of $h$ with nonzero linear coefficient: a pair sum
changes by the same constant for every $i$, so the indices where it
differs from the base pair sum are unchanged (the reflection
$i\mapsto191-i$ maps the set to itself). Thus the alternative
reading is asymmetric as well, and the obvious escapes through
changing the reading or shifting the weights to nonnegative values
do not remove the counterexample. (The symmetric function
$\phi_{\mathrm{up}}+\phi_{\mathrm{down}}$ mentioned in
Section~\ref{sec:obs3} is, in these terms,
$\phi+(-h)$ or $\phi+(14-h)$: its pair sums are
constant, $0$ and $28$ respectively.)

\section{Lean formalization}\label{sec:lean}

The result is formalized in Lean~4 (toolchain \texttt{v4.36.0})
\cite{lean} in the file
\path{Proofs/BGShuffle.lean} of the repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}. The file has
no \texttt{import} statements at all: it uses only the core library,
not Mathlib. The check file is \path{Proofs/Check/BGShuffle.lean}.
Status: \REPOSTATUS\ The definitions and the theorem, taken verbatim
from \path{Proofs/BGShuffle.lean}, are as follows (lines too long
for the page are wrapped, and each continuation is marked with a hooked
arrow):

\begin{Verbatim}[fontsize=\scriptsize,breaklines=true,breakanywhere=false]
namespace BGShuffle

/-- One round's edge list: for each nonempty column `j`, `j -> b` where the cell
    generated by the lowest remaining row `i` is `a : b` with `a = i + k*j`, `b = a % n`.
    `rem j` is the ascending list of rows not yet crossed out in column `j`. -/
def edgesOf (k n : Nat) (rem : List (List Nat)) : List (Nat × Nat) :=
  (List.range n).filterMap fun j =>
    match rem[j]? with
    | some (i :: _) => some (j, (i + k * j) % n)
    | _ => none

/-- Leaf pruning: repeatedly drop vertices that no alive vertex points to.
    Fuel `n` suffices (each non-cycle vertex is removed within `n` steps). -/
def pruneStep (es : List (Nat × Nat)) (alive : List Nat) : List Nat :=
  alive.filter fun v => es.any fun e => (alive.contains e.1) && (e.2 == v)

def prune (es : List (Nat × Nat)) (alive : List Nat) : Nat → List Nat
  | 0 => alive
  | m + 1 => prune es (pruneStep es alive) m

/-- Vertices lying on directed cycles of the functional graph. -/
def cycleNodes (n : Nat) (es : List (Nat × Nat)) : List Nat :=
  prune es (es.map Prod.fst) n

/-- Remaining rows of column `j` after crossing out its current lowest cell. -/
def crossOff (rem : List (List Nat)) (j : Nat) : List (List Nat) :=
  rem.set j (match rem[j]? with | some (_ :: t) => t | some [] => [] | none => [])

/-- Main loop with fuel `N` (each round assigns at least one cell).
    Returns the weight list `phi` indexed by subscript. -/
def algAux : Nat → Nat → Nat → List (List Nat) → List Nat → Nat → List Nat
  | 0, _, _, _, phi, _ => phi
  | fuel + 1, k, n, rem, phi, w =>
    let es := edgesOf k n rem
    if es.isEmpty then phi
    else
      let cyc := cycleNodes n es
      let phi' := cyc.foldl (fun p j =>
        match rem[j]? with
        | some (i :: _) => p.set (i + k * j) w
        | _ => p) phi
      let rem' := cyc.foldl crossOff rem
      algAux fuel k n rem' phi' (w + 1)

/-- The shuffling weight function produced by the §2.1 algorithm for `N = k*n`. -/
def phi (k n : Nat) : List Nat :=
  algAux (k * n) k n
    ((List.range n).map fun j => (List.range k).map fun i => i)
    (List.replicate (k * n) 999) 0

/-- Symmetric (paper p.6): `phi i + phi (N-1-i)` is independent of `i`. -/
def symmetric (k n : Nat) : Prop :=
  ∀ i : Fin (k * n), (phi k n)[i.val]! + (phi k n)[k * n - 1 - i.val]! = (phi k n)[0]! + (phi k n)[k * n - 1]!

-- Regression anchors: the paper's own tables.
example : phi 3 4 = [0,1,2,0,1,2,0,1,2,0,1,2] := by decide
example : phi 6 4 = [0,1,4,5,6,7,1,2,5,6,7,8,1,2,3,4,7,8,2,3,4,5,8,9] := by decide
example : phi 4 8 = [0,1,2,3,1,2,3,4,2,3,4,5,3,4,5,6,1,2,3,4,2,3,4,5,3,4,5,6,4,5,6,7] := by decide

theorem not_symmetric_6_32 : ¬ symmetric 6 32 := by
  intro h
  have h38 := h ⟨38, by decide⟩
  have h0 := h ⟨0, by decide⟩
  revert h38 h0
  decide +kernel

end BGShuffle
\end{Verbatim}

The three \texttt{example} lines are regression anchors: they check
that \texttt{phi} reproduces the three tables printed in \cite{bg}.
The theorem \texttt{BGShuffle.not\_symmetric\_6\_32} states
$\neg\,\texttt{symmetric 6 32}$. The proof specializes the assumed
symmetry to $i=38$ and $i=0$, obtaining
$\phi(38)+\phi(153)=\phi(0)+\phi(191)$, and closes the goal by
\texttt{decide +kernel}: the Lean kernel evaluates both sides on the
192-entry list (the four list indices \texttt{i.val},
\texttt{k*n-1-i.val}, \texttt{0}, \texttt{k*n-1} of \texttt{phi 6 32})
and reduces the false arithmetic equality. In Lean~4 (v4.36.0), plain
\texttt{decide} first evaluates the decision procedure by definitional
unfolding in the elaborator and then has the kernel recheck the proof;
the option \texttt{+kernel} skips the elaborator evaluation and leaves
the reduction to the kernel alone, which is much faster for a
computation of this size. Neither path runs compiled code (that would
be \texttt{native\_decide}, which is not used), and the proof
introduces no extra axioms.

The file \path{Proofs/Check/BGShuffle.lean} contains
\begin{Verbatim}[fontsize=\scriptsize]
import Proofs.BGShuffle

#print axioms BGShuffle.not_symmetric_6_32
\end{Verbatim}
and prints the single line
\begin{Verbatim}[fontsize=\scriptsize]
'BGShuffle.not_symmetric_6_32' depends on axioms: [propext]
\end{Verbatim}
Thus the axiom dependence is exactly \BGShuffleAxioms{}, a
subset of the three standard axioms of Lean that we accept
(\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}). The file contains
no \texttt{sorry}, no \texttt{admit}, no custom \texttt{axiom} and no
\texttt{native\_decide}. The build succeeds; the only linter
diagnostic is an unused-variable warning on the bound variable $j$
inside the \texttt{List.range n} map, which is harmless.

\begin{remark}[Scope]
The formalization proves the counterexample for the single pair
$(k,n)=(6,32)$: the negation of symmetry of
\texttt{phi 6 32}. It does not formalize Theorem~1 of \cite{bg} in
general (that the algorithm output satisfies Definition~1), nor the
scan of Section~\ref{sec:more}. The Definition~1 check of
Section~\ref{sec:counter} is a computational check on the explicit
table, independent of the Lean proof.
\end{remark}

\section{Computational checks}\label{sec:comp}

This section is a computational remark, not part of the proof. The
numbers of Sections~\ref{sec:counter}--\ref{sec:more} were recomputed
for this note with a fresh implementation of the algorithm of
Section~2.1 that imports no project module
(\path{.scratch/r53/bg164/note/verify.py}, log
\path{.scratch/r53/bg164/note/verify.log}), run under a 1 GB memory
cap in a single process at idle priority. The script finds directed
cycles by indegree pruning (Kahn's algorithm), independently of the
path-walking cycle finder used in the preliminary scripts below and of the leaf
pruning of the Lean definition; the indegree-pruning and
path-walking finders agree on every case reported here. Checks recorded in the log:
\begin{itemize}
\item The three anchor tables of \cite{bg} are reproduced exactly:
$\phi(3,4)$ (12 entries, 3 rounds, max $2$), $\phi(6,4)$ (24
entries, 10 rounds, max $9$), $\phi(4,8)$ (32 entries, 8 rounds,
max $7$).
\item For $(6,32)$: $15$ rounds, min $0$, max $14$, all $192$ cells
assigned; Definition~1 holds (all $32$ columns have multiset equal to
their block and all $32$ blocks are strictly increasing);
$\phi(0)=0$, $\phi(191)=14$, $\phi(38)=3$, $\phi(153)=10$,
$\phi(76)=7$, $\phi(115)=6$; the sum $\phi(i)+\phi(191-i)$ equals
$14$ at $188$ indices and $13$ at the four indices
$38,76,115,153$. The round-by-round cycle decomposition (weights $0$
to $14$; numbers of cells per round $1,6,15,21,15,12,16,21,15,12,
16,20,15,6,1$) is also recorded in the log.
\item The associated map $f$ of Section~\ref{sec:obs3} has $0$
violations of $f(191-i)=191-f(i)$, satisfies $\phi(f(a))=\phi(a)$ for
all $a$, and has $42$ cycles (sizes $1,2,3,6$); the fixed points are
$0,38,76,115,153,191$ with weights $0,3,7,6,10,14$. All four bad
indices are fixed points of $f$.
\item For $(6,64)$: $18$ rounds, max $17$, Definition~1 holds; bad
indices $\{76,153,230,307\}$ with sums $17$ (base) and $16$.
\item The scan of all $2068$ pairs $(k,n)$ with $k\ge2$, $n\ge1$,
$kn\le400$ finds exactly the two asymmetric pairs $(6,32)$ and
$(6,64)$; the $400$ pairs with $k=1$ are all symmetric.
\item Alternative readings: highest-ascending $h$ equals the rotation
$\phi(191-\cdot)$ of $\phi$, has the same bad set, and fails
Definition~1(ii); highest-decreasing $-h$ and reflected $14-h$ both
satisfy Definition~1 and have the same bad set, with pair sums
$-13$ vs base $-14$ and $15$ vs base $14$ respectively. The sums
$\phi_{\mathrm{up}}+\phi_{\mathrm{down}}$ are constant ($0$ for
$\phi+(-h)$, $28$ for $\phi+(14-h)$), confirming the paper's
existence statement for a symmetric weight function.
\end{itemize}
Earlier runs in the working directory agree: the preliminary script
\path{.scratch/r53/bg164/impl.py} with log \path{impl.log}, its
Definition~1 check \path{check2.py} with log \path{check2.log}, and
the independent adversarial review script
\path{.scratch/r53/bg164-review/review_impl.py} with log
\path{review_impl.log} (which also reproduces the three paper tables
and the bad set by two independent cycle finders). No claim in
Sections~\ref{sec:alg}--\ref{sec:lean} rests on these runs.

\section*{Acknowledgments}

This note and the accompanying Lean formalization were
produced with the assistance of Claude (Anthropic), an AI
system, for both the formalization and the writing, under the
author's direction. The author is Yufeng Liu (Hokkaido
University, ORCID \texttt{0009-0006-8032-7848}).

\end{document}